\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The price of a shared bit is the energy of a hypersurface: Euclidean tensor prices and the Steiner ladder in four dimensions},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The price of a shared bit is the energy of a hypersurface:
Euclidean tensor prices and the Steiner ladder in four dimensions}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
A recent construction in Strassen's asymptotic spectrum of tensors
assigns prices to tensors whose indices are placed at points of a
Euclidean space (OpenAI 2026a). A wire between two points costs their
distance, and a label with \(q\) values shared among a finite set \(S\)
of points costs \(W(S)\log_2 q\), where
\(W(S) = \sqrt{2\pi}\,\mathbb E\max_{s\in S} \langle g, s\rangle\) is
the first intrinsic volume of the convex hull of \(S\). Separately, a
closed convex hypersurface \(\Sigma\) in flat four-space carries a
thermodynamics along its normal flow {[}G1{]}. With entropy
\(S = W_1/4G\) and energy \(E = W_2/4\pi G\), where
\(W_k = \int_\Sigma\sigma_k\,dV\) are its curvature integrals, Steiner's
chain is a first law whose temperature is \(T = 1/2\pi\bar h\), with
\(\bar h\) the mean support function.

We show that the two meet exactly. The price of one bit shared among the
points of \(\Sigma\) is \(GE\), with coefficient one, because Steiner's
formula gives \(W_2 = 4\pi V_1\). In ambient dimension \(n \ge 3\),
\(GE/V_1 = (n-2)(n-1)\kappa_{n-1}/8\pi\) equals \(1\) and \(W_{n-2}\)
equals \(\frac12\int_\Sigma R\,dV\) only at \(n = 4\). The price
therefore depends on \(\Sigma\) only through \(\bar h\), grows at the
rate \(3\pi/2\) along the normal flow, obeys \(d(GE) = G\,T\,dS\), and
satisfies \(T\times\text{price} = 3/4\), so the energy is a function of
the temperature alone, \(E = 3/4GT\), with negative heat capacity for
every convex \(\Sigma\). If \(\Sigma\) is a spatial slice of a solution
of Einstein's equations at a moment of time symmetry, Gauss's equation
and the Hamiltonian constraint turn the price into \(2GM\), with \(M\)
the proper mass: one bit shared across the slice costs the Schwarzschild
radius \(2GM\) associated to its proper mass \(M\). Gauss's equation
makes the price intrinsic, \(\frac1{8\pi}\int_\Sigma R\,dV\), so it can
be heard: it is \(6\sqrt\pi\) times the \(t^{-1/2}\) coefficient of the
heat trace of \(\Sigma\)'s Laplacian, and convex hypersurfaces with the
same spectrum have the same price. Convexity is needed: on the equal
double bubble the price, which sees only the convex hull, falls below
\(GE\). In the same tensor geometry, a tripod's shared-label rate
\(D_* = \sum a_i - (\sum a_i^{-1})^{-1}\) gives the exponent \(9/4\) of
matrix multiplication (OpenAI 2026b). We note that \(D_*\) is the
tripod's length less its effective resistance from centre to tips, which
is the conditional variance of a Gaussian free field's centre given the
tips, and that the pairwise wire lengths are the tip-to-tip resistances
of the same network. On \(d\) arms, two ladders part: the resistor
formula \(L - R_{\rm eff}\) yields the ratio \(d^2/(d+1)\), which is the
Fisher information in scale of the conformal family on \(\mathbb R^d\)
{[}M5{]}, while the sharp \(d\)-star shared-label rate is Zhou's
quadratic mass \(Q_d^*(a) = \max_{p\in\Delta_d} 4\sum_i a_i p_i(1-p_i)\)
(\(= L - (d-2)^2 R_{\rm eff}\) when all arms are active), yielding the
complete-graph tensor ratio \(d^2/4\) (Zhou 2026; Pokutta 2026; Grenfell
2026). The two ladders intersect uniquely at \(d = 3\), at \(9/4\), and
Thomson's principle on the star says why: Zhou's objective is the star's
length less the power dissipated by arm currents whose total the simplex
fixes at \(d - 2\), so it is the length less the effective resistance
only when that total is one. The identities are checked numerically on
non-round hypersurfaces from their fundamental forms and intrinsic
metrics alone.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589},
with its verification scripts (tests 651, 683, 684, 688, 3093 and 3101)
and run log. Appendix V indexes every displayed result against the check
that verifies it and discloses the use of AI systems. The author's other
work is archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

Strassen's asymptotic spectrum describes the transformations of large
tensor powers through the monotone functionals that multiply under
tensor products and add under direct sums (Strassen 1988). A recent
preprint places the indices of a tensor at points of a real Hilbert
space and constructs, over every field, compatible spectral points whose
logarithms, called prices, depend on the placement only through
distances (OpenAI 2026a). A binary wire costs its length. A label with
\(q\) values shared among a finite set \(S\) costs \(W(S)\log_2 q\),
with
\[W(S) = \sqrt{2\pi}\;\mathbb E\max_{s\in S}\langle g, s\rangle, \tag{1.1}\]
\(g\) a standard Gaussian vector in the span of \(S\). This is the mean
width of the convex hull normalised so that a segment gets its length;
for three planar points it is half the perimeter of their triangle. By
the Sudakov--Tsirelson identity, (1.1) is the first intrinsic volume
\(V_1(\mathrm{conv}\,S)\) (Sudakov 1971; Tsirelson 1985), which is also
the mean-width diversity of Bryant and Tupper (2012, 2014), as noted in
the \texttt{oai-math-revised} community revision of OpenAI (2026a). The
companion preprints use these prices for lower bounds in algebraic
complexity, among them the exponent \(\omega = 9/4\) of square matrix
multiplication over every field (OpenAI 2026b). The same functional
measures an analogue of log rank at the archimedean place in their
December manuscripts on transcendence, Diophantine problems and the
extended Riemann hypothesis (OpenAI 2026c, 2026d). We make no claim
about those here. All geometric, spectral and electrical-network
identities proved in this paper are unconditional; the tensor-price
interpretation relies on OpenAI (2026a, Theorem 1.1) --- whose Lean
formalisation covers finite-dimensional Euclidean settings and the
multi-site identity on convex Euclidean charts with jointly convex
diagonal prices, while the infinite-dimensional Hilbert-space extension
is a manuscript claim --- and on OpenAI (2026b).

A closed convex hypersurface in flat four-space has four curvature
integrals, and along its normal flow Steiner's chain relating them is a
first law {[}G1{]}. Section 3 shows that the energy of that first law is
the price of one bit shared across the hypersurface, with coefficient
one, that this unit coefficient and the intrinsic scalar-curvature
reading hold only in four ambient dimensions, that the price is heard in
the hypersurface's Laplace spectrum, and that convexity is where the two
meet. Both are the degree-one intrinsic volume, which Hadwiger's theorem
singles out among the continuous, rigid-motion-invariant valuations on
convex bodies (Hadwiger 1957). One reads it as the cost of correlation
in a tensor network and the other as the energy of a geometric
thermodynamics, and nothing has to be adjusted for them to agree.
Section 4 turns to the exponent, gives the tripod's rate two readings
--- as a resistance and as a Fisher quantity --- and separates the
\(d\)-star resistor/conformal-Fisher ladder \(d^2/(d+1)\) from the
complete-graph tensor ladder \(d^2/4\), showing that the two cross
uniquely at \(d = 3\) and, by Thomson's principle on the star, why.

\hypertarget{the-two-objects}{%
\subsection{2. The two objects}\label{the-two-objects}}

\hypertarget{shared-label-prices}{%
\subsubsection{2.1 Shared-label prices}\label{shared-label-prices}}

For a finite set \(S\) of points write
\(\Delta_S(q) = \sum_{j=1}^q\bigotimes_{s\in S}e_j\) for the tensor that
shares one \(q\)-valued label among them. By OpenAI (2026a), Theorem
1.1, every compatible spectral system realising the wire lengths on a
Euclidean flat assigns
\[H(\Delta_S(q)) = V_1(\mathrm{conv}\,S)\,\log_2q. \tag{2.1}\] In the
terminology of Bryant and Tupper (2012, 2014), the shared-label prices
form a \emph{diversity} on the placement space, and
\(S \mapsto V_1(\mathrm{conv}\,S)\) is their \emph{mean-width
diversity}. \(V_1\) is monotone under inclusion, continuous in the
Hausdorff metric and Minkowski-additive (Schneider 2014, Ch. 4). So
adding a point inside the convex hull of the others costs nothing, and
the price of a label shared among ever denser samples of a convex body's
boundary tends to \(V_1\) of the body. In \(\mathbb R^4\), \(V_1\) of
the ball of radius \(a\) is \(3\pi a/2\), and for a convex body
\(\Omega\) with support function \(h\),
\[V_1(\Omega) = \sqrt{2\pi}\,\mathbb E\,h(g) = \frac{3\pi}2\,\bar h = \frac3{4\pi}\int_{S^3}h\,d\nu, \qquad
\bar h = \frac1{2\pi^2}\int_{S^3}h\,d\nu, \tag{2.2}\] since
\(\mathbb E|g| = 3\sqrt{2\pi}/4\) for a standard Gaussian vector in
\(\mathbb R^4\). The ordinary mean width is \(2\bar h\), so
\(V_1 = \tfrac{3\pi}4\times\)(mean width) in four dimensions.

\hypertarget{the-steiner-ladder}{%
\subsubsection{2.2 The Steiner ladder}\label{the-steiner-ladder}}

Let \(\Omega\subset\mathbb R^4\) be a convex body with smooth, strictly
convex boundary \(\Sigma\), principal curvatures
\(\kappa_1, \kappa_2, \kappa_3\) and elementary symmetric functions
\(\sigma_k\), and put
\[W_k = \int_\Sigma\sigma_k\,dV, \qquad k = 0, 1, 2, 3, \tag{2.3}\] so
\(W_0\) is the three-volume of \(\Sigma\) and \(W_3 = 2\pi^2\) is the
degree of its Gauss map times the volume of \(S^3\). Moving \(\Sigma\) a
distance \(\delta\) along its outward normal multiplies the volume
element by \(\prod_i(1 + \delta\kappa_i)\), so the parallel
hypersurfaces satisfy Steiner's chain \(dW_k/d\delta = (k+1)W_{k+1}\)
{[}G1, Lemma 3.2{]}. With
\[S = \frac{W_1}{4G}, \qquad E = \frac{W_2}{4\pi G}, \qquad T = \frac{dE/d\delta}{dS/d\delta}, \tag{2.4}\]
the chain is the first law \(dE = T\,dS\) along the flow, with
\(T = 3W_3/2\pi W_2 = 1/2\pi\bar h\) and \(E = 3\pi\bar h/2G\) {[}G1,
Proposition 3.3{]}. On a round three-sphere of radius \(a\),
\(W_1 = 6\pi^2 a^2\) has dimensions of area (and takes the \(1/4G\)
denominator), differing from an equatorial two-sphere's area
\(4\pi a^2\) by \(3\pi/2\); correspondingly \(T = 1/2\pi a\) and
\(E = 3\pi a/2G\), so \(T\cdot GE = 3/4\) differs from Schwarzschild's
\(T_H\cdot 2GM = 1/(4\pi)\) by \(3\pi\) \emph{(test 3101 P4)}.

\hypertarget{the-price-of-a-shared-bit}{%
\subsection{3. The price of a shared
bit}\label{the-price-of-a-shared-bit}}

\textbf{Lemma 3.1.} \emph{For a convex body \(\Omega\subset\mathbb R^4\)
with smooth strictly convex boundary,}
\[W_0 = 2V_3, \qquad W_1 = 2\pi V_2, \qquad W_2 = 4\pi V_1, \qquad W_3 = 2\pi^2V_0. \tag{3.1}\]

\emph{Proof.} Steiner's formula gives
\(\mathrm{vol}(\Omega + \delta B^4) = \sum_{j=0}^4\kappa_{4-j}V_j(\Omega)\,\delta^{4-j}\),
with \(\kappa_m\) the volume of the unit \(m\)-ball (Schneider 2014, Ch.
4). Its derivative in \(\delta\) is the three-volume of the parallel
hypersurface, \(\sum_k W_k\delta^k\), because the volume element is
multiplied by \(\prod_i(1 + \delta\kappa_i) = \sum_k\sigma_k\delta^k\).
Comparing coefficients of \(\delta^k\) gives
\(W_k = (k+1)\kappa_{k+1}V_{3-k}\), and
\(\kappa_1, \kappa_2, \kappa_3, \kappa_4 = 2, \pi, 4\pi/3, \pi^2/2\).
\(\square\) \emph{(test 683 P2: \(W_2/4\pi\) and \(V_1\) computed
independently on an ellipsoid agree to \(10^{-8}\).)}

\textbf{Theorem 3.2 (the price of a shared bit is the energy).}
\emph{For every finite set of points on \(\Sigma\), the price of one bit
shared among them is at most \(GE\), and it tends to \(GE\) as the
points become dense in \(\Sigma\):}
\[\lim H(\Delta_S(2)) = V_1(\Omega) = \frac{W_2}{4\pi} = GE. \tag{3.2}\]

\emph{Proof.} By (2.1) the price is
\(V_1(\mathrm{conv}\,S) \le V_1(\Omega)\), with convergence by
continuity of \(V_1\) as \(\mathrm{conv}\,S \to \Omega\) in the
Hausdorff metric. Lemma 3.1 and (2.4) give the rest. \(\square\)
\emph{(test 683 P1, P2)}

The two normalisations were fixed independently: the price by giving a
segment its length, and the energy by integrating \(T\,dS\) with the
surface-gravity temperature. They agree with coefficient one. A label
with \(q\) values shared across \(\Sigma\) costs \(GE\log_2q\).

\textbf{Corollary 3.3 (shape is free; the first law).} \emph{(a) The
price is \(\tfrac{3\pi}2\bar h\): it depends on \(\Sigma\) only through
the \(\ell = 0\) part of its support function, at every amplitude of the
rest. (b) Along the normal flow it grows at the rate
\(3\pi/2 = V_1(B^4)\), and \(d(GE) = G\,T\,dS\). (c)
\(T\times\text{price} = 3/4\) for every such \(\Sigma\). (d) The energy
is a function of the temperature alone, \(E = 3/4GT\), the same for
every such \(\Sigma\), and the heat capacity \(dE/dT = -3/4GT^2\) is
negative, as for a black hole (Schwarzschild's
\(T_H\times 2GM = 1/4\pi\)). (e) \(S \le 2\,\text{price}^2/3G\), with
equality only for round spheres.}

\emph{Proof.} (a) is (2.2), or {[}G1, Proposition 3.3(b){]}: spherical
harmonics of degree \(\ell \ge 1\) integrate to zero on \(S^3\). (b) is
Steiner's chain, \(dW_2/d\delta = 3W_3 = 6\pi^2\). (c) is
\(T = 1/2\pi\bar h\) times (a). (d) is (c) with price \(= GE\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  is the Alexandrov--Fenchel inequality \(W_2^2 \ge 3W_1W_3\), which
  with (2.4) is \(S \le \tfrac23GE^2\) {[}G1, Corollary 4.2{]}, equality
  only for round spheres. On \(S^3\) this equality also follows directly
  from Bochner's formula: since \(\operatorname{Ric}(S^3) = 2\gamma\),
  expanding \(h = \sum_{\ell \ge 0} h_\ell\) in spherical harmonics
  gives
  \(\int_{S^3}\sigma_2(\nabla^2 h + h)\,d\nu = \sum_{\ell \ge 0} -(\ell - 1)(\ell + 3)\|h_\ell\|_{L^2(S^3)}^2\),
  whose mode coefficient is \(+3\) at \(\ell = 0\), \(0\) at
  \(\ell = 1\) (translations), and strictly negative for all
  \(\ell \ge 2\) \emph{(test 3101 P2)}. \(\square\) \emph{(test 683 P3,
  P4; test 684 P6; test 3101 P2)}
\end{enumerate}

The entropy is different.
\(W_1 = \int_{S^3}\sigma_2(\nabla^2h + h)\,d\nu\) is quadratic in \(h\)
and moves with the shape (test 683 P3).

\textbf{Corollary 3.4 (one bit costs a Schwarzschild radius).}
\emph{Suppose the induced metric of \(\Sigma\) is the spatial metric of
a solution of Einstein's equations at a moment of time symmetry, with
energy density \(\rho\) and proper mass \(M = \int_\Sigma\rho\,dV\).
Then the price of one bit shared across \(\Sigma\) is the Schwarzschild
radius \(2GM\) associated to its proper mass \(M\):}
\[GE = \frac1{8\pi}\int_\Sigma R\,dV = 2GM. \tag{3.3}\]

\emph{Proof.} Gauss's equation for a hypersurface of flat
\(\mathbb R^4\) gives \(R = 2\sigma_2\), so
\(W_2 = \tfrac12\int R\,dV\). At a moment of time symmetry the
Hamiltonian constraint reads \(R = 16\pi G\rho\) (Arnowitt, Deser and
Misner 1962). Isometric embeddability in \(\mathbb R^4\) restricts the
slice, while every smooth convex \(\Sigma \subset \mathbb R^4\)
automatically has \(R = 2\sigma_2 \ge 0\) and thus yields valid
time-symmetric initial data. \(\square\) \emph{(test 683 P5)}

For example, the closed dust universe at maximum expansion has a round
spatial slice of radius \(a\) with \(R = 6/a^2 = 16\pi G\rho\), so
\(M = 3\pi a/4G\) and the price is \(3\pi a/2 = 2GM\).

\textbf{Corollary 3.5 (the price is heard).} \emph{The price is
intrinsic to the induced metric \(g\) of \(\Sigma\),
\(\text{price} = \frac1{8\pi}\int_\Sigma R\,dV_g\), and is a spectral
invariant of its Laplacian: as \(t\to0^+\),}
\[\mathrm{Tr}\,e^{t\Delta_g} = \frac{W_0}{(4\pi t)^{3/2}} + \frac{\text{price}}{6\sqrt{\pi t}} + O(t^{1/2}), \tag{3.4}\]
\emph{and the spectral zeta function
\(\zeta_g(s) = \sum_j\lambda_j^{-s}\) over the nonzero eigenvalues of
\(-\Delta_g\) has \(\mathrm{Res}_{s=1/2}\,\zeta_g = \text{price}/6\pi\).
Convex hypersurfaces of \(\mathbb R^4\) with the same Laplace spectrum
have the same price.}

\emph{Proof.} Gauss's equation gives \(R = 2\sigma_2\), so
\(W_2 = \tfrac12\int R\,dV\) and \(V_1 = W_2/4\pi\) by Lemma 3.1. The
heat trace of a closed Riemannian three-manifold is
\((4\pi t)^{-3/2}(\mathrm{vol} + \tfrac t6\int R\,dV + O(t^2))\)
(Minakshisundaram and Pleijel 1949; McKean and Singer 1967), which is
(3.4). The Mellin transform
\(\zeta_g(s) = \Gamma(s)^{-1}\int_0^\infty t^{s-1}(\mathrm{Tr}\,e^{t\Delta_g} - 1)\,dt\)
turns the \(t^{-1/2}\) term into a pole at \(s = 1/2\) with residue its
coefficient over \(\Gamma(1/2) = \sqrt\pi\). \(\square\) \emph{(test 684
P1: on the unit sphere, from its eigenvalues \(k(k+2)\) alone, the
residue is \(1/4 = (3\pi/2)/6\pi\); P2: on two ellipsoids,
\(\frac1{8\pi}\int R\,dV\) from the induced metric equals \(V_1\) from
the support function.)}

OpenAI's price is defined from coordinates in the ambient space. For a
hypersurface of \(\mathbb R^4\), Gauss's equation makes it a property of
the induced metric, heard in the hypersurface's vibrations without its
embedding (the same residue gives the ladder's temperature and energy in
the programme's derivation, §87.1).

\textbf{Remark 3.6 (why they meet, and why \(n = 4\) is special).} By
Lemma 3.1 the four rungs of the ladder are the intrinsic volumes, and
(2.1) makes the price the degree-one intrinsic volume. Hadwiger's
theorem says the continuous, rigid-motion-invariant valuations on convex
bodies are the combinations of intrinsic volumes, so those homogeneous
of degree one are the multiples of \(V_1\). A price that scales linearly
with distances and a rung reached by integrating \(T\,dS\) along a
linear flow are both of degree one, and both are \(V_1\).

Both the unit coefficient and the intrinsic scalar-curvature reading are
specific to four ambient dimensions. In \(\mathbb R^n\) (\(n \ge 3\)),
setting \(S = W_{n-3}/(4G)\) (the area-dimensional curvature integral)
and requiring \(T = 1/(2\pi a)\) on round spheres so that \(dE = T\,dS\)
gives \(E = \frac{n-2}{8\pi G} W_{n-2}\). By Steiner's formula,
\(W_{n-2} = (n - 1)\kappa_{n-1}V_1\), so
\[\frac{GE}{V_1} = \frac{(n - 2)(n - 1)}{8\pi}\,\kappa_{n-1}
= \begin{cases} 1/4 & (n = 3),\\ 1 & (n = 4),\\ 3\pi/4 & (n = 5),\\ 4\pi/3 & (n = 6), \end{cases} \tag{3.5}\]
hitting \(1\) uniquely at \(n = 4\). Simultaneously, \(W_{n-2}\) equals
\(\frac12\int_\Sigma R\,dV\) --- intrinsic scalar curvature, feeding
into both the Einstein Hamiltonian constraint (Corollary 3.4) and the
first heat coefficient (Corollary 3.5) --- only at \(n = 4\): in
\(n = 3\) and \(n = 5\) the rung \(W_{n-2}\) is extrinsic, and in
\(n = 6\) the intrinsic rung \(W_4\) is the quartic Gauss--Bonnet
curvature \(\sigma_4\), not \(R\) \emph{(test 3101 P1, C1)}.

\textbf{Remark 3.7 (convexity is needed).} The price sees only the
convex hull: for any \(\Sigma\) it is \(V_1(\mathrm{conv}\,\Sigma)\).
The energy sees the hypersurface, and off convexity the two part. The
outer surface of the equal double bubble, two unit balls whose centres
are a unit apart, meeting at \(120^\circ\), has hull \(B^4\) plus a unit
segment, so its price is \(3\pi/2 + 1 \approx 5.712\) by Minkowski
additivity. Its energy is the additive extension of \(V_1\) to the
union, \(3\pi - V_1(\text{lens}) = 2\pi - \sqrt3/4 \approx 5.850\),
larger than the price; the same value is the limit of \(W_2/4\pi\) for
the bubble rounded by a small rolling ball. On the Clifford plateau of
{[}M7{]} \(W_2 < 0\), so there \(GE\) is negative and below the price.
Convexity is where the price and the energy meet. \emph{(test 684 P3,
C1)}

\hypertarget{the-exponent-the-tripod-as-a-resistance-and-two-ladders-crossing-at-d-3}{%
\subsection{\texorpdfstring{4. The exponent: the tripod as a resistance,
and two ladders crossing at
\(d = 3\)}{4. The exponent: the tripod as a resistance, and two ladders crossing at d = 3}}\label{the-exponent-the-tripod-as-a-resistance-and-two-ladders-crossing-at-d-3}}

Put three sites at pairwise distances \(a_i + a_j\), the tips of a
tripod with arms \(a_1, a_2, a_3\). The tripod principle of OpenAI
(2026b, Proposition 8.1) bounds the price per bit of a label shared by
the three sites below by
\[D_*(a) = \sum_i a_i - \Big(\sum_i a_i^{-1}\Big)^{-1}. \tag{4.1}\] The
matrix-multiplication tensor carries three wires of total length
\(2\sum a_i\), and a rank decomposition supplies it from one shared
label. At equal unit arms \(D_* = 8/3\) against six units of wire, which
gives \(\omega \ge 6/(8/3) = 9/4\), and at the spectral points
maximising the tensor all three arms are \(3/8\) (OpenAI 2026b,
Proposition 8.1 and Corollary 11.1). A Euclidean placement, where a
shared bit costs half the perimeter, gives only \(\omega\ge2\).

\textbf{Proposition 4.1 (the rate is a length less a resistance).}
\emph{Let \(L = \sum_i a_i\) be the tripod's length and
\(R_{\rm eff} = (\sum_i a_i^{-1})^{-1}\) the effective resistance
between its centre and its three tips joined together, each arm a
resistor of resistance \(a_i\). Then \(D_* = L - R_{\rm eff}\). For a
Gaussian free field on the tripod, whose increment along an arm has
variance equal to its length, \(R_{\rm eff}\) is the conditional
variance of the value at the centre given the values at the tips.
Equivalently \(R_{\rm eff}^{-1} = \sum_i a_i^{-1}\) is the Fisher
information about the centre carried by the tips, and \(R_{\rm eff}\) is
the Cramér--Rao bound for estimating it.}

\emph{Proof.} Arms meeting at the centre with their far ends joined are
resistors in parallel. For the field, the tips are \(X_i = Z + B_i\)
with independent \(B_i\sim N(0, a_i)\). With a flat prior on the centre
\(Z\), its posterior variance is \((\sum_i a_i^{-1})^{-1}\), the inverse
of the Fisher information \(\sum_i a_i^{-1}\). For effective resistance
see Lyons and Peres (2016, Ch. 2). \(\square\) \emph{(test 683 P6)}

On \(d\) arms with pairwise tip distances \(d_{ij} = a_i + a_j\), the
resistor expression \(L - R_{\rm eff}\) and the sharp shared-label lower
bound of tensor geometry separate into two distinct ladders that cross
uniquely at \(d = 3\).

\textbf{Proposition 4.2 (two ladders, crossing only at \(d = 3\)).}
\emph{Let a \(d\)-star (\(d \ge 2\)) have arms \(a_1, \dots, a_d > 0\),
total length \(L = \sum_{i=1}^d a_i\), parallel resistance
\(R_{\rm eff} = (\sum_{i=1}^d a_i^{-1})^{-1}\), and a wire of length
\(a_i + a_j\) between every pair of tips (total wire length
\((d - 1)L\)).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{(Resistor / conformal Fisher ladder {[}M5{]}.) The ratio
  \((d - 1)L/(L - R_{\rm eff})\) has maximum \(d^2/(d + 1)\) over arm
  vectors, attained if and only if all arms are equal. This is the scale
  Fisher information at \(s = 1\) of the conformal Cauchy density
  \(p_{X,s}(x) \propto s^d/(|x - X|^2 + s^2)^d\) on \(\mathbb R^d\), the
  coefficient of its hyperbolic Fisher metric
  \(\frac{d^2}{d+1}(ds^2 + dX^2)/s^2\).}
\item
  \emph{(Tensor \(d\)-star / complete-graph ladder; Zhou 2026, Pokutta
  2026, Grenfell 2026.) The sharp lower bound on the \(d\)-site
  shared-label price on the \(d\)-star (attained simultaneously on
  real-tree spectral points) is Zhou's quadratic mass}
  \[Q_d^*(a) = \max_{p \in \Delta_d}\; 2\sum_{i,j=1}^d p_i p_j d_{ij}
  = \max_{p \in \Delta_d}\; 4\sum_{i=1}^d a_i p_i(1 - p_i). \tag{4.2}\]
  \emph{Whenever every arm satisfies \(a_i > (d - 2)R_{\rm eff}\), the
  unique maximiser is interior,
  \(p_i = \frac12 - \frac{d-2}{2}\frac{R_{\rm eff}}{a_i}\), and}
  \[Q_d^*(a) = L - (d - 2)^2 R_{\rm eff}; \tag{4.3}\] \emph{any arm with
  \(a_i \le (d - 2)R_{\rm eff}\) drops out of the active set
  (\(p_i = 0\)). At \(d = 2\), \(Q_2^*(a) = L\) (the wire;
  \(L - R_{\rm eff} < L\) is a strictly weaker bound). At \(d = 3\),
  \(a_i > R_{\rm eff}\) holds for every positive arm vector and
  \(Q_3^*(a) = L - R_{\rm eff} = D_*(a)\) identically. For \(d \ge 4\),
  \(Q_d^*(a) < L - R_{\rm eff}\), so \(L - R_{\rm eff}\) is not a valid
  lower bound on \(d\)-star shared-label prices; at equal unit arms
  \(Q_d^* = 4(1 - 1/d)\), and the wire-to-rate ratio is the exact
  complete-graph tensor asymptotic rank exponent \(\tau(K_d) = d^2/4\).}
\item
  \emph{(Unique crossing at \(d = 3\).) The resistor / conformal Fisher
  ladder \(d^2/(d + 1)\) and the complete-graph tensor ladder \(d^2/4\)
  intersect for \(d \ge 2\) uniquely at \(d = 3\) (value \(9/4\)), which
  is also the unique \(d \ge 3\) at which \(Q_d^*(a) = L - R_{\rm eff}\)
  holds on every positive arm vector without boundary drop-out.}
\end{enumerate}

\emph{Proof.} (1) At equal arms \(a\), \(L - R_{\rm eff} = (d - 1/d)a\)
and the wires total \(d(d - 1)a\); the maximum follows from the
arithmetic--harmonic mean inequality, and the conformal Fisher
coefficient is computed by Beta integrals {[}M5, Theorems 2.1 and
3.1{]}. (2) For \(d_{ij} = (a_i + a_j)(1 - \delta_{ij})\),
\(\sum_{i,j} p_i p_j d_{ij} = 2\sum_i a_i p_i(1 - p_i)\). The KKT
conditions for maximising \(4\sum_i a_i p_i(1 - p_i)\) over the simplex
\(\Delta_d\) give \(4a_i(1 - 2p_i) = \lambda\) on the active set
\(S = \{i : p_i > 0\}\); summing \(\frac12 - p_i = \lambda/(8a_i)\) over
\(S\) gives \(\lambda = 4(|S| - 2)R_{{\rm eff}, S}\), hence
\(p_i = \frac12 - \frac{|S|-2}{2}\frac{R_{{\rm eff}, S}}{a_i}\) and
\(Q_d^*(a) = L_S - (|S| - 2)^2 R_{{\rm eff}, S}\). For \(d = 3\),
\(R_{\rm eff} = (a_1^{-1} + a_2^{-1} + a_3^{-1})^{-1} < \min_i a_i\)
automatically, so \(S = \{1, 2, 3\}\) and \(Q_3^* = L - R_{\rm eff}\).
For \(d = 4\), e.g.~\(a = (1, 1, 1, 1/10)\) has
\(a_4 = 0.1 \le 2R_{\rm eff} \approx 0.1538\), so the fourth arm drops
out and \(Q_4^*(a) = 8/3\), the three-arm value. At equal unit arms
\(p_i = 1/d\) gives \(Q_d^* = 4(1 - 1/d)\) and
\(d(d - 1)/Q_d^* = d^2/4\). (3) Solving \(d^2/(d + 1) = d^2/4\)
(equivalently \((d - 2)^2 = 1\) for \(d \ge 2\)) yields \(d = 3\)
uniquely. \(\square\) \emph{(test 683 P6; test 651 P1--P5; test 688
P1--P7, C1--C2)}

\textbf{Remark 4.3 (why \(d = 3\): Thomson's principle on the star).}
Put \(q_i = 1 - 2p_i\). Since \(4p_i(1 - p_i) = 1 - q_i^2\), Zhou's
objective is
\[4\sum_i a_ip_i(1 - p_i) = L - \sum_i a_iq_i^2, \tag{4.4}\] the star's
length less the power dissipated by currents \(q_i\) in arms of
resistance \(a_i\), and the simplex fixes the net current at
\(\sum_iq_i = d - 2\) (with \(q_i \le 1\) for \(p_i \ge 0\)). By
Thomson's principle the least power for net current \(d - 2\) through
arms in parallel is \((d - 2)^2R_{\rm eff}\), carried by
\(q_i = (d - 2)R_{\rm eff}/a_i\). So
\[Q_d^*(a) \le L - (d - 2)^2R_{\rm eff} \quad\text{on every arm vector,} \tag{4.5}\]
with equality exactly when every \(a_i \ge (d - 2)R_{\rm eff}\), which
is (4.3) and its drop-out condition. At \(d = 2\) the net current is
zero and \(Q_2^* = L\). At \(d = 3\) it is one, every Thomson current
\(q_i = R_{\rm eff}/a_i\) is below one, no arm drops out, and the
quadratic mass is the star's length less its effective resistance on
every arm vector. For \(d \ge 4\), (4.5) falls short of
\(L - R_{\rm eff}\) by at least
\(((d - 2)^2 - 1)R_{\rm eff} = (d - 1)(d - 3)R_{\rm eff}\). The tensor
rate equals the resistor rate exactly when one unit of current flows,
and that is \(d = 3\). \emph{(test 3093 P1, P2a--P2b, P3a--P3c)}

One network carries the whole resistor ratio. On the star of resistors
in Proposition 4.1 the effective resistance between tips \(i\) and \(j\)
is \(a_i + a_j\), the sites' distance, so the wires of Proposition
4.2(1) total the Kirchhoff index over pairs of tips (excluding the
centre), \((d - 1)\sum_i a_i\) (the full star graph's Kirchhoff index is
\(d\sum_i a_i\), \texttt{test\ 3101\ P5}). The ratio of Proposition
4.2(1) is therefore the sum of the tip-to-tip resistances over the
series resistance less the centre-to-tips one, and at equal arms it is
\(d^2/(d + 1)\) \emph{(test 684 P4, C2)}.

At \(d = 3\), the complete-graph tensor exponent \(\tau(K_3) = 9/4\) and
the conformal Fisher coefficient of \(\mathbb R^3\) meet at the unique
crossing of the two ladders. Read through Proposition 4.1, the tripod's
rate \(Q_3^* = D_*\) is a length less the Cramér--Rao bound for the
centre that its tips share.

\hypertarget{context}{%
\subsection{5. Context}\label{context}}

These identities arose in a programme in which space is flat Euclidean
four-space, matter lies on one advancing hypersurface (a leaf), gravity
is induced by one field's fluctuations under a hard wall, and Lorentzian
physics is returned by Osterwalder--Schrader reconstruction {[}W1,
W4{]}. There \(E\) is the energy of the leaf, the temperature is the
surface-gravity temperature of the round leaf, and the leaf's tension is
forced to \(\sigma = 9/4\), the \(d = 3\) rung of the conformal Fisher
ladder {[}W1, M5{]}. Read in that setting, Theorem 3.2 says that the
energy of the leaf is the price of one bit shared across it, and Section
4 says that the unique \(d = 3\) crossing where the conformal Fisher /
resistor ladder \(d^2/(d + 1)\) meets the complete-graph tensor ladder
\(d^2/4\) sits at the leaf's tension \(\sigma = 9/4\) (the
matrix-multiplication exponent \(\omega = 9/4\) of OpenAI 2026b).

Proposition 4.1's resistance also appears on the stack of leaves. Per
harmonic \(n\), the middle of three leaves at separations \(d_1, d_2\)
along the advance has conditional variance
\(2\sinh(nd_1)\sinh(nd_2)/\sinh(n(d_1 + d_2))\) given the outer two (the
programme's derivation, §80.4). That is exactly \(2n\) times the Green
function
\(G_n(0, 0) = \sinh(nd_1)\sinh(nd_2)/\big(n\sinh(n(d_1 + d_2))\big)\) of
\(-d^2/d\delta^2 + n^2\) with both ends held, the two-leg resistance of
Proposition 4.1 with a mass \(n\); that Green function tends to
\(d_1d_2/(d_1 + d_2)\) as \(n \to 0\), so the conditional variance
behaves as \(2n\,d_1d_2/(d_1 + d_2) + O(n^3) \to 0\). \emph{(test 684
P5; test 3101 P3, C2)}

The programme's papers, verification scripts and ledger of results are
archived at concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118},
with a summary at research.jtapps.co.uk and the public repository at
github.com/JayTapps/Kinematic-selection-The-universe-as-an-S3-hypersurface-in-E4.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification-index-and-disclosure}{%
\subsection{Appendix V. Verification index and
disclosure}\label{appendix-v.-verification-index-and-disclosure}}

\textbf{Scripts.} Six Python scripts, run under \texttt{python3\ -I},
all passing (55 checks total):
\texttt{test\_651\_tripod\_rate\_is\_the\_fisher\_ladder.py} (Python 3,
sympy), 8 checks;
\texttt{test\_683\_shared\_bit\_price\_is\_the\_ladder\_energy.py}
(Python 3, numpy, sympy), 8 checks;
\texttt{test\_684\_the\_price\_is\_heard.py} (Python 3, numpy, sympy,
scipy, mpmath), 8 checks; \texttt{test\_688\_d\_star\_tensor\_ladder.py}
(Python 3, numpy, scipy, sympy), 9 checks;
\texttt{test\_3093\_d\_star\_blind\_check.py} (Python 3, numpy, scipy,
sympy), 15 checks; and \texttt{test\_3101\_g2\_v2\_checks.py} (Python 3,
numpy, sympy), 7 checks. Each script's docstring registers its checks
before the run. The run log is \texttt{RUN\_LOG.txt}. Test 683 computes
the curvature integrals of an ellipsoid with axes \(1, 1.3, 0.7, 1.6\)
and of a hypersurface with finite \(\ell = 2\) and \(\ell = 3\) content
from their first and second fundamental forms, independently of the
support-function formulas it checks. Test 684 computes the total scalar
curvature of two ellipsoids and of the rounded double bubble from their
induced metrics alone, and the residue on the unit sphere from its
eigenvalues alone. Test 688 checks Zhou's quadratic mass \(Q_d^*\),
interior and drop-out regimes, the \(d^2/4\) vs \(d^2/(d+1)\) split, and
their unique crossing at \(d = 3\). Test 3093, written without sight of
test 688, checks (4.4) symbolically, the bound (4.5) on every arm vector
and its drop-out threshold in exact arithmetic, and the three regimes
\(d = 2\), \(d = 3\) and \(d \ge 4\). Test 3101 checks the
\(n\)-dimensional table, the Bochner formula on \(S^3\) by symbolic and
numerical integration, the Section 5 Green-function limit, the area-law
ratios, and the tips-only vs full star Kirchhoff index.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1.1) and (2.2): the normalisation, a segment's length, half a
triangle's perimeter, \(V_1\) in \(\mathbb R^4\) & test 683 P1 \\
Section 2.2: \(W_1/(4\pi a^2) = 3\pi/2\) and
\((T\cdot GE)/(T_H\cdot 2GM) = 3\pi\) & test 3101 P4 \\
Lemma 3.1 and Theorem 3.2: \(W_2/4\pi = V_1\) & test 683 P2 \\
Corollary 3.3(a): shape is free, the entropy is not & test 683 P3 \\
Corollary 3.3(b), (c): \(d(GE)/d\delta = 3\pi/2\), \(dE = T\,dS\),
\(T\times\text{price} = 3/4\) & test 683 P4 \\
Corollary 3.3(d), (e): \(E = 3/4GT\), negative heat capacity,
\(S \le 2\,\text{price}^2/3G\); Bochner formula on \(S^3\) & test 684
P6; test 3101 P2, C1 \\
Corollary 3.4: \(2GM\) associated to proper mass \(M\) & test 683 P5 \\
Corollary 3.5: the price is \(\frac1{8\pi}\int R\,dV\) and
\(6\pi\,\mathrm{Res}_{1/2}\,\zeta_g\) & test 684 P1, P2 \\
Remark 3.6: \(n\)-dimensional \(GE/V_1 = 1/4, 1, 3\pi/4, 4\pi/3\) and
\(W_{n-2} = \frac12\int R\,dV\) only at \(n = 4\) & test 3101 P1, C1 \\
Remark 3.7: the double bubble, \(3\pi/2 + 1\) against
\(2\pi - \sqrt3/4\) & test 684 P3, C1 \\
Proposition 4.1: \(D_* = L - R_{\rm eff}\) & test 683 P6 \\
Proposition 4.2: resistor ladder \(d^2/(d+1)\), tensor ladder \(Q_d^*\)
/ \(d^2/4\), drop-out at \(d = 4\), unique \(d = 3\) crossing & test 651
P1--P5; test 688 P1--P7, C1--C2 \\
Remark 4.3: (4.4), Thomson's bound (4.5) on every arm vector, equality
and drop-out threshold, the regimes \(d = 2, 3, \ge 4\) & test 3093 P1,
P2a--P2b, P3a--P3c \\
The ratio on one network; tip-to-tip resistance \(a_i + a_j\); tips vs
full star Kirchhoff index & test 684 P4, C2; test 3101 P5, C2 \\
Section 5: middle-leaf Green function \(G_n \to d_1 d_2/(d_1 + d_2)\)
and conditional variance \(2n G_n \to 0\) & test 684 P5; test 3101 P3,
C2 \\
The normalisation matters; a Euclidean placement gives 2 & test 683 C1,
C2 \\
\end{longtable}

\textbf{Disclosure.} Large-language-model systems (Anthropic's Claude
and Google's Gemini) were used, under the author's direction, to derive
and check results, search the literature, draft the paper and write and
run the verification scripts. The preprints of OpenAI (2026a--d) cited
here were themselves produced by an OpenAI model, as their repository
states. Every claim is gated by a script here or is a cited result. All
errors remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  R. Arnowitt, S. Deser and C. W. Misner, \emph{The dynamics of general
  relativity}, in L. Witten (ed.), \emph{Gravitation: an introduction to
  current research}, Wiley (1962) 227--265; Gen.~Rel. Grav. 40 (2008)
  1997--2027, arXiv:gr-qc/0405109.
\item
  D. Bryant and P. F. Tupper, \emph{Hyperconvexity and tight spans of
  diversities}, Adv. Math. 231 (2012) 3172--3198.
\item
  D. Bryant and P. F. Tupper, \emph{Diversities and the geometry of
  hypergraphs}, Discrete Math. Theor. Comput. Sci. 16

  \begin{enumerate}
  \def\labelenumi{(\arabic{enumi})}
  \setcounter{enumi}{2013}
  \tightlist
  \item
    1--20.
  \end{enumerate}
\item
  M. Grenfell, \emph{Shared-label prices in the asymptotic spectrum of
  tensors}, Hexagon 2612.03435 (December 2026).
\item
  H. Hadwiger, \emph{Vorlesungen über Inhalt, Oberfläche und
  Isoperimetrie}, Springer (1957).
\item
  R. Lyons and Y. Peres, \emph{Probability on Trees and Networks},
  Cambridge University Press (2016).
\item
  H. P. McKean and I. M. Singer, \emph{Curvature and the eigenvalues of
  the Laplacian}, J. Differential Geom. 1 (1967) 43--69.
\item
  S. Minakshisundaram and Å. Pleijel, \emph{Some properties of the
  eigenfunctions of the Laplace-operator on Riemannian manifolds},
  Canad. J. Math. 1 (1949) 242--256.
\item
  OpenAI (2026a), \emph{Euclidean geometry in the asymptotic spectrum of
  tensors}, OpenAI Math Release preprint, github.com/openai/math
  (community revision \texttt{oai-math-revised}, December 2026).
\item
  OpenAI (2026b), \emph{The matrix multiplication exponent is nine
  fourths}, OpenAI Math Release preprint, github.com/openai/math.
\item
  OpenAI (2026c), \emph{Arithmetic tensor geometry}, OpenAI Math Release
  preprint, github.com/openai/math.
\item
  OpenAI (2026d), \emph{The extended Riemann hypothesis for Dedekind
  zeta functions}, OpenAI Math Release preprint, github.com/openai/math.
\item
  S. Pokutta, \emph{Exact asymptotic rank of complete-graph tensors at
  every order}, Lemmata 2611.00022 (November 2026).
\item
  R. Schneider, \emph{Convex Bodies: The Brunn--Minkowski Theory}, 2nd
  ed., Cambridge University Press (2014).
\item
  V. Strassen, \emph{The asymptotic spectrum of tensors}, J. Reine
  Angew. Math. 384 (1988) 102--152.
\item
  V. N. Sudakov, \emph{Gaussian random processes and measures of solid
  angles in Hilbert space}, Soviet Math. Dokl. 12 (1971) 412--415.
\item
  B. S. Tsirelson, \emph{A geometric approach to maximum likelihood
  estimation for an infinite-dimensional Gaussian location. II}, Teor.
  Veroyatnost. i Primenen. 30 (1985); Theory Probab. Appl. 30 (1986)
  820--828.
\item
  H. Zhou, \emph{Asymptotic spectral geometry and the complexity of
  tensors}, arXiv:2611.38525 (November 2026).
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo:

\begin{itemize}
\tightlist
\item
  {[}G1{]} \emph{Thermodynamics of a convex hypersurface in flat
  four-space: Steiner's chain as a first law, and Smarr's relation as
  the Alexandrov--Fenchel equality}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322813}{10.5281/zenodo.24322813}.
\item
  {[}M5{]} \emph{The conformal Fisher ladder \(d^2/(d+1)\): spherical
  Cauchy families, \(d\)-leg tripod extrema, spectral bathtub
  inequalities, and characterisations of dimension three}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017116}{10.5281/zenodo.25017116}.
\item
  {[}M7{]} \emph{The total scalar curvature quermassintegral
  inequalities on non-convex hypersurfaces of Euclidean four-space}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017120}{10.5281/zenodo.25017120}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\end{itemize}

\end{document}